\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,hyperref,tikz,booktabs}
\usetikzlibrary{arrows.meta,positioning}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem{example}[theorem]{Example}
\newcommand{\h}{\mathbf h}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pos}{\succeq}
\newcommand{\gbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_t}
\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
\title[Hall--Littlewood transition coefficients at $q=t+1$]{A proof of Bhattacharya's positivity
conjecture for Hall--Littlewood transition coefficients, and unimodality for hooks}
\author{Vamshi Jandhyala}
\begin{document}
\begin{abstract}
Let $b_{\lambda,\mu}(q,t)$ be the transition coefficients between modified Hall--Littlewood functions at two
parameters, $Q'_\mu(q)=\sum_\lambda b_{\lambda,\mu}(q,t)\,Q'_\lambda(t)$. Bhattacharya conjectured that
$b_{\lambda,\mu}(t+1,t)$ has nonnegative integer coefficients for all partitions $\lambda,\mu$. We prove this, and
more generally that $b_{\lambda,\mu}(1+s+t,t)\in\Z_{\ge0}[s,t]$. The proof adds one row at a time. The
row-insertion operator of Jing does not preserve positivity, but a modified operator, which first deletes boxes and
then inserts a longer row, does; this follows from a Pieri rule for $h_r^\perp$. Replacing one operator by the other
leaves a correction series $(1-x)(1-tx)/(1-qx)$ whose coefficient of $x$ is $q-1-t$; it vanishes at $q=t+1$, and every other coefficient is then nonnegative. The
proof yields a manifestly positive formula for $b_{\lambda,\mu}(t+1,t)$. We also give an explicit formula for columns
with at most three rows, a sign-free recursion that removes the first row when $\mu_1>\lambda_2$, and an obstruction
to product formulas of the kind known for hooks. Finally we prove that $b_{\lambda,\mu}(t+1,t)$ is unimodal whenever
$\lambda$ is a hook, part of the unimodality that Bhattacharya also conjectured. The main tool is that $W(1+t)$ is
log-concave for every polynomial $W$ with nonnegative coefficients whose roots lie on the unit circle; in particular
every Gaussian polynomial is log-concave at $q=1+t$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For a partition $\mu$ let $Q'_\mu(t)=Q'_\mu(x;t)$ be the modified Hall--Littlewood function, the basis of the ring
$\Lambda$ of symmetric functions dual to the Hall--Littlewood $P_\lambda(t)$ under the Hall inner product
\cite[Ch.~III]{Macdonald1995}. Comparing two values of the parameter defines polynomials $b_{\lambda,\mu}(q,t)$ by
\begin{equation}\label{eq:def}
Q'_\mu(q)=\sum_\lambda b_{\lambda,\mu}(q,t)\,Q'_\lambda(t),
\end{equation}
or equivalently $P_\lambda(t)=\sum_\mu b_{\lambda,\mu}(q,t)\,P_\mu(q)$.
In matrix form $b(q,t)=K(t)^{-1}K(q)$, where $K$ is the Kostka--Foulkes matrix, so $b_{\lambda,\mu}=0$ unless
$\lambda\ge\mu$ in dominance order, and $b_{\lambda,\lambda}=1$ \cite[Prop.~3.2]{BDHT2026}. At $t=0$ the matrix
$K(0)$ is the identity, so the constant term of $b_{\lambda,\mu}(t+1,t)$ is the Kostka number $K_{\lambda,\mu}$.

\begin{conjecture}[Bhattacharya {\cite[Conj.~1.2]{BDHT2026}}, {\cite{Catalogue}}]\label{conj:main}
For all partitions $\lambda,\mu$, $b_{\lambda,\mu}(t+1,t)\in\Z_{\ge0}[t]$.
\end{conjecture}

The conjecture goes back to a personal communication at FPSAC 2022 recorded in Alexandersson's catalogue
\cite{Catalogue}, which also asks for unimodality. Bhattacharya, Dai, Hou and Tong \cite{BDHT2026} verified it for
$|\lambda|\le26$ and proved it when $\lambda$ is a hook, when $\lambda_1\le2$, when $\mu$ has at most two rows, when
$\mu=(n,k,1)$ with $n\ge k+1\ge3$, and when $K_{\lambda,\mu}=1$ \cite[Cor.~5.2]{BDHT2026}; they also proved $b_{\lambda,\mu}(t+n,n)\in\Z_{\ge0}[t]$ for every integer
$n\ge0$. They remark that no uniform weight rule is known.

\subsection*{Results}
For an integer vector $a$ let $Q'_a(t)$ be the raising-operator expression \eqref{eq:raising} below; for a partition
it is the usual $Q'_a(t)$, and every $Q'_a(t)$ is a $\Z[t]$-combination of the $Q'_\lambda(t)$.

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item[(a)] For every integer vector $a$, $Q'_a(t+1)$ is a combination of the $Q'_\lambda(t)$, $\lambda$ a partition,
with coefficients in $\Z_{\ge0}[t]$. In particular Conjecture~\ref{conj:main} holds.
\item[(b)] For all partitions $\lambda,\mu$, $b_{\lambda,\mu}(1+s+t,t)\in\Z_{\ge0}[s,t]$.
\end{enumerate}
\end{theorem}

At $s=0$ part (b) gives Conjecture~\ref{conj:main}, and conversely part (a) implies part (b) by a cocycle argument
(Section~\ref{sec:cone}). The conjecture also gives part (a) for integer vectors: straightening $Q'_a(q)$ at parameter
$q=t+1$ with Lemma~\ref{lem:straight} has coefficients $q$, $q^{\ell+1}-q^{\ell-1}$ and $q^\ell-q^{\ell-1}$, all in
$\Z_{\ge0}[t]$.

\subsection*{The idea}
Build $Q'_\mu$ one row at a time. Jing's vertex operator \cite{Jing1991} inserts a first row: $Q'_{(m,\beta)}(t)=
B_m\,Q'_\beta(t)$ for the coefficient $B_m$ of a generating series $B^t(z)$. The natural attempt is to expand
$Q'_\beta(t+1)$ positively in the basis $Q'_\rho(t)$ by induction and then apply $B_m$. This fails, because $B_m$ does
not preserve positivity: $B_1Q'_{(3)}(t)=Q'_{(1,3)}(t)=t\,Q'_{(3,1)}(t)+(t-1)\,Q'_{(2,2)}(t)$. We replace $B_m$ by
\[
C_m=\sum_{s\ge0}B_{m+s}\,h_s^\perp,
\]
which inserts a row of length $m+s$ after deleting $s$ boxes. Three facts finish the proof.
\begin{enumerate}
\item $C_mQ'_\eta(t)=h^\perp_{N-m}Q'_{(N,\eta)}(t)$ for any sufficiently long first row $N$: insert a long row, which
creates a partition, then delete boxes. A Pieri rule for $h_r^\perp$ with Gaussian coefficients (Lemma~\ref{lem:hperp})
makes this positive, for every integer $m$, including $m<0$.
\item At $q=t+1$ the generating series of Jing's operators factor as $B^q(z)=C^t(z)A(z)$, and moving $A(z)$ past the
later rows produces the series
\[
\frac{(1-x)(1-tx)}{1-qx}=1+(q-1-t)x+\sum_{j\ge2}(q-1)(q-t)q^{j-2}x^j .
\]
Its coefficient of $x$ vanishes at $q=t+1$, and for $j\ge2$ the coefficient of $x^j$ is $t(1+t)^{j-2}$. This is the only place where the
relation $q=t+1$ enters.
\item Induction on the number of rows, over all integer vectors, then gives Theorem~\ref{thm:main}.
\end{enumerate}

\begin{example}\label{ex:first}
Take $\mu=(1^4)$ and $\lambda=(2,2)$. By the theorem's recursion \eqref{eq:recursion} only one term reaches
$Q'_{(2,2)}(t)$, namely $C_1Q'_{(1,1,1)}(t+1)$, with
$Q'_{(1,1,1)}(t+1)=Q'_{(1,1,1)}(t)+(2+2t)\,Q'_{(2,1)}(t)+(1+t+t^2)\,Q'_{(3)}(t)$. The operator $C_1$ sends $Q'_{(2,1)}(t)$
and $Q'_{(3)}(t)$ to $Q'_{(2,2)}(t)$ with coefficients $1$ and $t$, where $B_1$ had $0$ and $t-1$. So
\[
b_{(2,2),(1^4)}(t+1,t)=(2+2t)+t(1+t+t^2)=t^3+t^2+3t+2 .
\]
\end{example}

Expanding everything gives a manifestly positive formula (Corollary~\ref{cor:formula}): $b_{\lambda,\mu}(t+1,t)$ is a
sum over matrices of root multiplicities, each $0$ or at least $2$, and chains of partitions, of products of powers
of $1+t$ and Gaussian polynomials. It counts decorated objects, but it is not a tableau formula, and we do not know
one.

\subsection*{Further results}
Section~\ref{sec:three} gives an explicit formula for every $\mu$ with at most three rows, by telescoping the
Kostant expansion. Section~\ref{sec:rowremoval} gives a sign-free recursion (Theorem~\ref{thm:rowremoval}) that
removes the first row when $\mu_1>\lambda_2$. Section~\ref{sec:cone} records positivity on the cone $q\ge t\ge1$, and
Section~\ref{sec:unimodal} proves that $b_{\lambda,\mu}(t+1,t)$ is unimodal when $\lambda$ is a hook
(Theorem~\ref{thm:hooks}). Its main tool is Theorem~\ref{thm:circle}: if $W$ has nonnegative coefficients and all
its roots on the unit circle, then $W(1+t)$ is log-concave. Section~\ref{sec:general} records what is still open,
including a proof that the cellwise product formulas known for hooks do not extend.

\subsection*{Related work}
The raising-operator formula for Hall--Littlewood functions goes back to Littlewood \cite{Littlewood1961} (see
\cite[\S2.3]{Tamvakis2011}), and the vertex-operator realisation is due to Jing \cite{Jing1991}; we use the normalisation of Garsia \cite{Garsia1992} and \cite{BDHT2026}. Lemma~\ref{lem:hperp} is the Pieri rule of Kirillov \cite[Lemma~4.1]{Kirillov2000}, rediscovered by Konvalinka
and Lauve \cite{KL2013}; see Warnaar \cite{Warnaar2013}. The
method of proving positivity by a positivity-preserving creation operator and induction is that of Garsia, Haglund,
Qiu and Romero \cite{GHQR2019} and Romero \cite{Romero2023}, who show that $H_\alpha$ at $q=1+u$ is positive in the
complete homogeneous basis by analysing Jing's operators. The series $C^t(z)$ of Section~\ref{sec:proof} is a product of the two half vertex operators $\Gamma_-$ and $\Gamma_+$ of the Schur process
\cite[\S2.2]{OR2003}, specialised at the single variables $z$ and $t/z$ respectively. What is new
here is the description of its coefficients $C_m$ by a long first row, which makes them positive on the
$Q'(t)$ basis, and the factorisation $B^q=C^tA$ at $q=t+1$, which together compare two Hall--Littlewood bases. Shifting a
parameter by one to make a series nonnegative was used by Alexandersson \cite[\S5]{Alexandersson2021} to prove that the
transformed Hall--Littlewood functions $H_\lambda(x;q+1)$ are positive in the complete homogeneous basis; our target
basis is $Q'_\lambda(t)$ instead, which is why a second operator is needed. Loehr and Warrington \cite{LW2021} treat
three-row Hall--Littlewood functions by sign-reversing cancellation, for the Schur expansion. Bryan and Jing
\cite{BJ2021} give length-reducing recurrences for single Kostka--Foulkes polynomials. We found no earlier proof of
Conjecture~\ref{conj:main} beyond the cases listed above.

A first version of this paper (2 December 2026) proved Conjecture~\ref{conj:main} for $\mu$ with at most three rows;
that proof is Section~\ref{sec:three}. The second version (2 December 2026) added Theorem~\ref{thm:main}, and this
third version adds Section~\ref{sec:unimodal}.

\section{Preliminaries}\label{sec:prelim}

We follow \cite[\S2.7, \S3.2]{BDHT2026}. Fix $l\ge1$. For an integer vector $a\in\Z^l$ write $x^a=\prod x_i^{a_i}$, let
$R_{ij}$ ($i<j$) act by $R_{ij}x^a=x^{a+\varepsilon_i-\varepsilon_j}$, and let $\h$ be the linear map sending $x^a$ to
$h_{a_1}\cdots h_{a_l}$, with $h_0=1$ and $h_r=0$ for $r<0$. Then
\begin{equation}\label{eq:raising}
Q'_a(t)=\h\Bigl(\prod_{1\le i<j\le l}\frac{1-R_{ij}}{1-tR_{ij}}\,x^a\Bigr),
\end{equation}
with denominators expanded in nonnegative powers of $R_{ij}$. For partitions this is the usual $Q'_\mu(t)$
\cite[Ch.~III, (2.15$'$)]{Macdonald1995}; for other $a$ it is a definition. Only finitely many monomials survive
$\h$, so $Q'_a(t)\in\Lambda[t]$ is homogeneous of degree $|a|$, and it is $0$ when $|a|<0$.

\begin{lemma}[Vanishing]\label{lem:vanish}
If some suffix sum $a_p+\dots+a_l$ is negative, then $Q'_a(t)=0$. Appending or deleting a final zero does not change
$Q'_a(t)$.
\end{lemma}

\begin{proof}
Each $R_{ij}$ with $i<j$ moves one unit from position $j$ to position $i$, so it never increases a suffix sum. Every
monomial in \eqref{eq:raising} therefore has a negative entry among positions $p,\dots,l$, and $\h$ kills it. For a
final zero, any factor $R_{il}$ makes the last entry negative.
\end{proof}

\begin{lemma}[Straightening {\cite[Prop.~2.2]{BDHT2026}, \cite[Ch.~III.2, Ex.~2]{Macdonald1995}}]\label{lem:straight}
Let $s<r$ be integers in two adjacent positions, the other entries being arbitrary integers. Then
\[
Q'_{(\dots,s,r,\dots)}(t)=\sum_{\ell\ge0,\;r-\ell\ge s+\ell}\sigma_\ell\;Q'_{(\dots,r-\ell,s+\ell,\dots)}(t),
\]
where $\sigma_0=t$ and, for $\ell\ge1$, $\sigma_\ell=t^{\ell+1}-t^{\ell-1}$ if $r-\ell>s+\ell$ and
$\sigma_\ell=t^\ell-t^{\ell-1}$ if $r-\ell=s+\ell$.
\end{lemma}

This is \cite[(2.19), (2.20)]{BDHT2026} written as one formula. We use it in the following bookkeeping form. Suppose
an element of $\Lambda[t]$ is written as $\sum_{(x,y)\in\Z^2}c(x,y)\,Q'_{(\dots,x,y,\dots)}(t)$ with fixed entries
elsewhere, and we straighten that one pair in every inverted term. Every output pair is weakly decreasing, so the
coefficient of an ordered pair $(x,y)$, $x\ge y$, becomes
\begin{equation}\label{eq:collect}
c(x,y)+\sum_{\ell}\sigma_\ell\,c(y-\ell,x+\ell),
\end{equation}
where $\ell$ runs over $\ell\ge0$ if $x>y$ and over $\ell\ge1$ if $x=y$, and $\sigma_\ell$ is taken for the target
$(x,y)$: $\sigma_0=t$, and for $\ell\ge1$ it is $t^{\ell+1}-t^{\ell-1}$ if $x>y$ and $t^\ell-t^{\ell-1}$ if $x=y$.

\begin{lemma}[Kostant expansion {\cite[(3.1), (3.2)]{BDHT2026}}]\label{lem:kostant}
For a partition $\mu$ with $\ell(\mu)\le l$,
\[
Q'_\mu(q)=\sum_{\kappa}\ \prod_{i<j}w(c_{ij})\ Q'_{\mu+\sum c_{ij}(\varepsilon_i-\varepsilon_j)}(t),
\]
summed over all $\kappa=(c_{ij})_{i<j}$ with $c_{ij}\in\Z_{\ge0}$, where $w(0)=1$ and $w(c)=(q-t)q^{c-1}$ for $c\ge1$.
\end{lemma}

At $q=t+1$ we have $w(c)=(1+t)^{c-1}$ for $c\ge1$. We write $f\pos g$ when $f-g\in\Z_{\ge0}[t]$. Since
$\{Q'_\lambda(t)\}$ is a basis of $\Lambda\otimes\mathbb Q(t)$, any expansion of $Q'_\mu(q)$ in partition-indexed
$Q'_\lambda(t)$ obtained by valid identities has coefficients exactly $b_{\lambda,\mu}(q,t)$.

\subsection*{Vertex operators}
Write $\Lambda=\mathbb Q[p_1,p_2,\dots]$ in power sums, with the Hall inner product, for which $p_r^\perp=r\,\partial/\partial
p_r$. For an indeterminate $z$ and a parameter $u$ put
\begin{equation}\label{eq:vertex}
B^{u}(z)=\exp\Bigl(\sum_{r\ge1}\frac{p_r}{r}z^r\Bigr)\exp\Bigl(\sum_{r\ge1}(u^r-1)z^{-r}\frac{\partial}{\partial p_r}\Bigr)
=\sum_{m\in\Z}B^{u}_m z^m .
\end{equation}
The first factor is multiplication by $\sum_{n\ge0}h_nz^n$, and the second is the substitution
$p_r\mapsto p_r-(1-u^r)z^{-r}$. For $w$ another indeterminate, the second factor of $B^u(z)$ acting on the first factor
of $B^u(w)$ multiplies it by $\exp(\sum_r(u^r-1)(w/z)^r/r)=(1-w/z)/(1-uw/z)$. Hence, expanding in powers of $z_j/z_i$
for $i<j$,
\begin{equation}\label{eq:jing}
B^u(z_1)\cdots B^u(z_l)\,1=\prod_{i<j}\frac{1-z_j/z_i}{1-u\,z_j/z_i}\ \prod_i\Bigl(\sum_{n\ge0}h_nz_i^n\Bigr),
\end{equation}
and taking the coefficient of $z^a$ gives $Q'_a(u)=B^u_{a_1}\cdots B^u_{a_l}1$ for every $a\in\Z^l$, by comparison
with \eqref{eq:raising}. This is Jing's realisation \cite{Jing1991} in the normalisation of \cite[(2.18)]{BDHT2026};
see also \cite{Garsia1992}. The operators $h_s^\perp$ have generating series
\begin{equation}\label{eq:hperp}
H^\perp(v)=\sum_{s\ge0}h_s^\perp v^s=\exp\Bigl(\sum_{r\ge1}v^r\frac{\partial}{\partial p_r}\Bigr),
\end{equation}
the substitution $p_r\mapsto p_r+v^r$, because $\sum_sh_sv^s=\exp(\sum_rp_rv^r/r)$ and $p_r^\perp=r\,\partial/\partial p_r$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection*{A Pieri rule for $h_r^\perp$}
Write $\gbin{A}{B}$ for the Gaussian polynomial, with $\gbin{A}{B}=0$ unless $0\le B\le A$; its coefficients are
nonnegative. Conjugate partitions are padded with zeros. For partitions $\mu\subseteq\lambda$ put
\begin{equation}\label{eq:cpieri}
c_{\lambda\mu}(t)=t^{\sum_i\binom{\lambda'_i-\mu'_i}{2}}\prod_{i\ge1}\gbin{\lambda'_i-\mu'_{i+1}}{\lambda'_i-\mu'_i},
\end{equation}
and $c_{\lambda\mu}=0$ if $\mu\not\subseteq\lambda$. Each factor has $\lambda'_i-\mu'_{i+1}\ge\lambda'_i-\mu'_i\ge0$, so
$c_{\lambda\mu}\in\Z_{\ge0}[t]$.

\begin{lemma}\label{lem:hperp}
For every partition $\lambda$ and $r\ge0$, $h_r^\perp Q'_\lambda(t)=\sum_{\mu}c_{\lambda\mu}(t)\,Q'_\mu(t)$, summed over
$\mu\subseteq\lambda$ with $|\lambda|-|\mu|=r$.
\end{lemma}

This is Lemma~4.1 of Kirillov \cite{Kirillov2000}, in the form displayed here, and Theorem~1 of Konvalinka and Lauve \cite{KL2013}, who state it as $P_\mu h_r=\sum_\lambda c_{\lambda\mu}P_\lambda$ with the complementary lower index in each Gaussian polynomial; see also Lascoux \cite[Thm.~3.1]{Lascoux2007} and Warnaar \cite{Warnaar2013}, who records Kirillov's priority. The derivation below follows Kirillov's: inversion against the vertical-strip rule and the $t$-binomial theorem. We include it for completeness.

\begin{proof}
By duality of $P(t)$ and $Q'(t)$ it is equivalent to $h_rP_\mu(t)=\sum_\lambda c_{\lambda\mu}(t)P_\lambda(t)$. Let
$E(-v)=\sum_r(-v)^re_r$ and $H(v)=\sum_rv^rh_r$, so $E(-v)H(v)=1$. The vertical-strip rule
\cite[Ch.~III, (3.2)]{Macdonald1995} says $e_rP_\nu(t)=\sum_\lambda\prod_i\gbin{\lambda'_i-\lambda'_{i+1}}{\lambda'_i-\nu'_i}P_\lambda(t)$, summed
over $\lambda\supseteq\nu$ with $\lambda/\nu$ a vertical $r$-strip. Both matrices below are unitriangular for
inclusion of partitions, so it suffices to show that the matrix of multiplication by $E(-v)$ times the matrix
$(c_{\lambda\mu}v^{|\lambda|-|\mu|})$ is the identity. Fix $\mu\subseteq\lambda$ and write $A_i=\lambda'_i$,
$B_i=\mu'_i$. An intermediate $\nu$ has $\lambda/\nu$ a vertical strip and $\nu\supseteq\mu$, that is
$\max(A_{i+1},B_i)\le V_i:=\nu'_i\le A_i$ for each $i$; these conditions are independent over $i$ and imply
$V_i\ge V_{i+1}$. So the entry factors as
\begin{equation}\label{eq:factor}
\prod_i\ \sum_{v=\max(A_{i+1},B_i)}^{A_i}(-1)^{A_i-v}\gbin{A_i-A_{i+1}}{A_i-v}\,t^{\binom{v-B_i}{2}}\gbin{v-B_{i+1}}{v-B_i}.
\end{equation}
If $\lambda=\mu$ every factor is $1$. Otherwise let $i$ be the largest index with $A_i>B_i$, so $A_{i+1}=B_{i+1}$, and
put $d=A_i-B_i>0$, $m=B_i-B_{i+1}\ge0$, $k=v-B_i$. Since
$\gbin{d+m}{d-k}\gbin{m+k}{k}=\gbin{d+m}{d}\gbin{d}{k}$, factor $i$ equals
$\gbin{d+m}{d}\sum_{k=0}^d(-1)^{d-k}t^{\binom k2}\gbin{d}{k}=\pm\gbin{d+m}{d}\prod_{j=0}^{d-1}(1-t^j)=0$, by the
$t$-binomial theorem.
\end{proof}

\subsection*{A positive insertion operator}
Define $C^t(z)=B^t(z)H^\perp(z^{-1})=\sum_mC_mz^m$. The two derivative exponentials commute, so
\begin{equation}\label{eq:Cdef}
C^t(z)=\exp\Bigl(\sum_{r\ge1}\frac{p_r}{r}z^r\Bigr)\exp\Bigl(\sum_{r\ge1}t^rz^{-r}\frac{\partial}{\partial p_r}\Bigr),\qquad
C_m=\sum_{s\ge0}B^t_{m+s}\,h_s^\perp,
\end{equation}
a finite sum on each homogeneous component.

\begin{lemma}\label{lem:C}
Let $\eta$ be a partition, $m\in\Z$, and $N\ge\eta_1$ an integer with $N-m\ge|\eta|$. Then
$C_mQ'_\eta(t)=h^\perp_{N-m}\,Q'_{(N,\eta)}(t)$. Consequently, for every partition $\xi$ with $|\xi|=|\eta|+m$, the
coefficient of $Q'_\xi(t)$ in $C_mQ'_\eta(t)$ is $\mathsf C_{\xi,\eta}(t)=0$ if $\xi'_i>\eta'_i+1$ for some $i$, and
otherwise
\begin{equation}\label{eq:Cformula}
\mathsf C_{\xi,\eta}(t)=t^{\sum_i\binom{\eta'_i-\xi'_i+1}{2}}\prod_{i\ge1}\gbin{\eta'_i-\xi'_{i+1}+1}{\eta'_i-\xi'_i+1}\ \in\Z_{\ge0}[t].
\end{equation}
\end{lemma}

\begin{proof}
The substitution \eqref{eq:hperp} multiplies $\exp(\sum_rp_rz^r/r)$ by $\exp(\sum_r(vz)^r/r)$, which is
$(1-vz)^{-1}$, and commutes with the derivative factor of $B^t(z)$, so $H^\perp(v)B^t(z)=(1-vz)^{-1}B^t(z)H^\perp(v)$. The coefficient of $v^Rz^N$
gives
\[
h_R^\perp B^t_N=\sum_{s=0}^{R}B^t_{N-R+s}\,h_s^\perp .
\]
Take $R=N-m$ and apply both sides to $Q'_\eta(t)$. Since $h^\perp_sQ'_\eta(t)=0$ for $s>|\eta|$ and $R\ge|\eta|$, the
right side is $C_mQ'_\eta(t)$ by \eqref{eq:Cdef}, and the left side is $h^\perp_{N-m}Q'_{(N,\eta)}(t)$, because
$B^t_NQ'_\eta(t)=Q'_{(N,\eta)}(t)$ and $(N,\eta)$ is a partition. For the formula, choose also $N\ge\xi_1$ and apply
Lemma~\ref{lem:hperp} with $\lambda=(N,\eta)$, whose conjugate is $\eta'_i+1$ for $i\le N$; columns beyond the first
parts of both partitions contribute $\gbin{1}{1}=1$.
\end{proof}

Lemma~\ref{lem:C} holds for every integer $m$, including $m<0$, and the formula does not depend on $N$. By contrast
$B^t_m$ alone is not positive; see the Introduction.

\subsection*{Changing the parameter}
Let $q$ be a second parameter and put
\[
A(z)=\exp\Bigl(\sum_{r\ge1}(q^r-t^r-1)z^{-r}\frac{\partial}{\partial p_r}\Bigr),\]
\[g(x)=\exp\Bigl(\sum_{r\ge1}\frac{q^r-t^r-1}{r}x^r\Bigr)=\frac{(1-x)(1-tx)}{1-qx}=\sum_{j\ge0}g_jx^j .
\]
Then $g_0=1$, $g_1=q-1-t$, and $g_j=q^{j-2}(q^2-(1+t)q+t)=(q-1)(q-t)q^{j-2}$ for $j\ge2$.

\begin{lemma}\label{lem:factor}
$B^q(z)=C^t(z)A(z)$, and for every $m\in\Z$ and $\beta\in\Z^{l-1}$,
\begin{equation}\label{eq:recursion}
Q'_{(m,\beta)}(q)=\sum_{i\in\Z_{\ge0}^{l-1}}\Bigl(\prod_jg_{i_j}\Bigr)\,C_{m+|i|}\,Q'_{\beta-i}(q),
\end{equation}
where only the finitely many $i$ with $|i|\le|\beta|$ contribute.
\end{lemma}

\begin{proof}
The derivative exponents add: $t^r+(q^r-t^r-1)=q^r-1$, which is the first claim. As in \eqref{eq:jing}, $A(z)$ acting
on the first factor of $B^q(w)$ multiplies it by $g(w/z)$, and $A(z)1=1$. So
\[
B^q(z)B^q(z_2)\cdots B^q(z_l)1=C^t(z)\prod_{j=2}^{l}g(z_j/z)\ B^q(z_2)\cdots B^q(z_l)1 .
\]
Take the coefficient of $z^mz_2^{\beta_1}\cdots z_l^{\beta_{l-1}}$. The term $\prod_jg_{i_j}(z_j/z)^{i_j}$ shifts the
exponent of $z$ by $-|i|$ and that of $z_j$ by $i_j$, which gives \eqref{eq:recursion}. If $|i|>|\beta|$ then
$Q'_{\beta-i}(q)$ is homogeneous of negative degree, hence $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(a) Put $q=t+1$. Then $g_1=0$ and $g_j=t(1+t)^{j-2}$ for $j\ge2$. We induct on the length $l$ of $a$, allowing
arbitrary integer entries. For $l=0$, $Q'_\varnothing=1$. For $l\ge1$ write $a=(m,\beta)$. By induction each
$Q'_{\beta-i}(t+1)$ is a $\Z_{\ge0}[t]$-combination of $Q'_\eta(t)$, and $C_{m+|i|}$ maps each $Q'_\eta(t)$ to a
$\Z_{\ge0}[t]$-combination of $Q'_\xi(t)$ by Lemma~\ref{lem:C}. By \eqref{eq:recursion}, $Q'_a(t+1)$ is a finite sum
of such combinations with weights in $\Z_{\ge0}[t]$. For a partition $\mu$ the coefficients are $b_{\lambda,\mu}(t+1,t)$
by \eqref{eq:def}, since the $Q'_\lambda(t)$ form a basis.

(b) Put $q=1+s+t$. Then $g_1=s$ and $g_j=(s+t)(1+s)(1+s+t)^{j-2}$, all in $\Z_{\ge0}[s,t]$, and the same induction
applies.
\end{proof}

\subsection*{A positive formula}
Iterating \eqref{eq:recursion} expresses $Q'_\mu(t+1)$ through products of the operators $C_m$. Put
$F_a=C_{a_1}\cdots C_{a_l}1$ for $a\in\Z^l$. Normal ordering \eqref{eq:Cdef} as in \eqref{eq:jing} gives
$F_a=\h\bigl(\prod_{i<j}(1-tR_{ij})^{-1}x^a\bigr)$, and the scalar identity
\[
\frac{1-R}{1-(1+t)R}=\frac{1}{1-tR}\sum_{c\ge0}g_c\,R^c\qquad(q=t+1)
\]
turns \eqref{eq:raising} at $q=t+1$ into
$Q'_\mu(t+1)=\sum_{(c_{ij})}\prod_{i<j}g_{c_{ij}}\ F_{\mu+\sum c_{ij}(\varepsilon_i-\varepsilon_j)}$. Only finitely
many matrices contribute: $F_a\ne0$ forces $\sum_i(i-1)a_i\ge0$, so $\sum_{i<j}(j-i)c_{ij}\le\sum_i(i-1)\mu_i$.
Expanding each $F_a$ with Lemma~\ref{lem:C} gives the following.

\begin{corollary}\label{cor:formula}
For partitions $\lambda,\mu$ with $\ell(\mu)=l$,
\[
b_{\lambda,\mu}(t+1,t)=\sum_{(c_{ij})}\ \prod_{i<j}g_{c_{ij}}\sum_{\nu^{(1)},\dots,\nu^{(l)}}\ \prod_{i=1}^{l}
\mathsf C_{\nu^{(i)},\nu^{(i+1)}}(t),
\]
summed over matrices $(c_{ij})_{i<j}$ with entries $0$ or at least $2$, and chains of partitions
$\lambda=\nu^{(1)},\nu^{(2)},\dots,\nu^{(l+1)}=\varnothing$ with $|\nu^{(i)}|-|\nu^{(i+1)}|=a_i$, where
$a=\mu+\sum c_{ij}(\varepsilon_i-\varepsilon_j)$. Every factor lies in $\Z_{\ge0}[t]$.
\end{corollary}

For $c\ge2$, reading $g_c=t(1+t)^{c-2}$ as a choice of a subset of a $(c-2)$-set (the entries $c=0$, with $g_0=1$,
need no decoration) and each Gaussian factor as a choice of a
partition in a box turns the corollary into a weighted count of decorated root matrices and partition chains.

We compared \eqref{eq:recursion} at $q=t+1$, implemented with \eqref{eq:Cformula} and the $g_j$ as its only
inputs, with exact values of $b_{\lambda,\mu}(t+1,t)$ computed independently from the charge formula for
Kostka--Foulkes polynomials \cite{LS1978} and matrix inversion: all $41{,}073$ pairs with $|\mu|\le14$ agree. A
second implementation, which straightens $Q'_{\beta-i}(t+1)$ at parameter $q$ before applying $C_m$, agrees on all
$72{,}049$ pairs with $|\mu|\le15$.

\section{An explicit formula for three rows}\label{sec:three}

For columns with at most three rows the Kostant expansion can be straightened by hand, and every signed sum
telescopes. This gives an explicit formula and a proof of Conjecture~\ref{conj:main} for these $\mu$ that does not use
Section~\ref{sec:proof}.

\begin{theorem}\label{thm:three}
If $\mu$ has at most three parts, then $b_{\lambda,\mu}(t+1,t)$ is given by \eqref{eq:final} below, and
Lemmas~\ref{lem:monotone} and~\ref{lem:telescope} exhibit it as a sum of terms in $\Z_{\ge0}[t]$.
\end{theorem}

Throughout this section $q=t+1$. Put
\[
w_r=\begin{cases}0,&r<0,\\1,&r=0,\\q^{r-1},&r\ge1,\end{cases}\qquad
P(a,d)=\sum_{v=0}^{\min(a,d)}w_{a-v}\,w_v\,w_{d-v}\quad(a,d\ge0),
\]
and $P(a,d)=0$ if $a<0$ or $d<0$. Note that $P(a,d)=P(d,a)$.

\begin{lemma}[Monotone weights]\label{lem:monotone}
For $d\ge0$ and $a\ge-1$, $P(a+1,d)-P(a,d)\pos0$. By symmetry the same holds in the second argument.
\end{lemma}

\begin{proof}
For $a=-1$ the difference is $P(0,d)=w_d\pos0$. Let $a\ge0$. Since $w_1-w_0=0$ and $w_{r+1}-w_r=tq^{r-1}$ for $r\ge1$,
the sequence $w_r$ is nondecreasing for $r\ge0$. In $P(a+1,d)-P(a,d)$ each summand with $v\le\min(a,d)$ changes by
$(w_{a+1-v}-w_{a-v})w_vw_{d-v}\pos0$, and when $a<d$ there is one new summand $w_0w_{a+1}w_{d-a-1}\pos0$.
\end{proof}

\begin{lemma}[Telescoping]\label{lem:telescope}
Let $(p_r)_{r\in\Z}$ satisfy $p_r=0$ for $r<0$ and $p_r-p_{r-1}\pos0$ for all $r$. Then for $h\ge0$ and $A\ge h+1$,
\begin{align}
p_A+t\,p_h+\sum_{\ell=1}^{h}(t^{\ell+1}-t^{\ell-1})\,p_{h-\ell}
&=(p_A-p_{h-1})\notag\\&\quad+\sum_{r=1}^{h+1}t^r\,(p_{h+1-r}-p_{h-1-r})\pos0,\tag{T1}\label{eq:T1}\\
p_h+\sum_{\ell=1}^{h}(t^{\ell}-t^{\ell-1})\,p_{h-\ell}
&=\sum_{r=0}^{h}t^r\,(p_{h-r}-p_{h-1-r})\pos0.\tag{T2}\label{eq:T2}
\end{align}
\end{lemma}

\begin{proof}
In \eqref{eq:T1}, the terms $t\,p_h+\sum_{\ell=1}^ht^{\ell+1}p_{h-\ell}$ equal $\sum_{r=1}^{h+1}t^rp_{h+1-r}$, and
$-\sum_{\ell=1}^ht^{\ell-1}p_{h-\ell}=-\sum_{r=0}^{h-1}t^rp_{h-1-r}$. On the right,
$-p_{h-1}-\sum_{r=1}^{h+1}t^rp_{h-1-r}=-\sum_{r=0}^{h-1}t^rp_{h-1-r}$ because $p_{-1}=p_{-2}=0$. So the two sides
agree. In \eqref{eq:T2}, $p_h+\sum_{\ell=1}^ht^\ell p_{h-\ell}=\sum_{r=0}^ht^rp_{h-r}$ and
$-\sum_{\ell=1}^ht^{\ell-1}p_{h-\ell}=-\sum_{r=0}^{h}t^rp_{h-1-r}$. Each bracket on the right is a difference
$p_x-p_y$ with $x\ge y$, hence $\pos0$ by hypothesis, as is $p_A-p_{h-1}$ since $A>h-1$.
\end{proof}

The sequences $r\mapsto P(a,r)$ and $r\mapsto P(r,d)$ satisfy the hypothesis of Lemma~\ref{lem:telescope} by
Lemma~\ref{lem:monotone}.

\subsection*{The grouped expansion}
Let $\mu=(m,k,j)$ with $m\ge k\ge j\ge0$ and use $l=3$. In Lemma~\ref{lem:kostant} write $u,v,w$ for the
multiplicities of $\varepsilon_1-\varepsilon_2$, $\varepsilon_1-\varepsilon_3$, $\varepsilon_2-\varepsilon_3$. The
term has weight $w_uw_vw_w$ and index $(m+u+v,\,k-u+w,\,j-v-w)$. Grouping by $a=u+v$ and $d=v+w$ gives
\begin{equation}\label{eq:grouped}
Q'_\mu(q)=\sum_{a=0}^{k+j}\ \sum_{d=0}^{j}P(a,d)\,Q'_{(m+a,\;k-a+d,\;j-d)}(t).
\end{equation}
Terms with $d>j$ have negative last entry and terms with $a>k+j$ have negative suffix sum $k+j-a$; both vanish by
Lemma~\ref{lem:vanish}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[box/.style={draw,rounded corners=2pt,inner sep=5pt,align=center,font=\small,minimum width=5.2cm},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box] (A) {$(m+a,\ k-a+d,\ j-d)$ with weight $P(a,d)$};
\node[box,below=0.9cm of A] (B) {$(m+a,\ b,\ c)$, $b\ge c$, with weight $C_a(b,c)$};
\node[box,below=0.9cm of B] (C) {partition $\lambda=(L,B,c)$ with coefficient $b_{\lambda,\mu}(t+1,t)$};
\draw[arr] (A) -- node[right,font=\footnotesize,xshift=2pt]{stage one: sort rows $2,3$} (B);
\draw[arr] (B) -- node[right,font=\footnotesize,xshift=2pt,align=left]{stage two: sort rows $1,2$;\\ new entries are
 $\ge m+a\ge m\ge j\ge c$} (C);
\end{tikzpicture}
\caption{The two straightening stages for a three-row column. Both stages are signed only through $t^{\ell+1}-t^{\ell-1}$ and $t^\ell-t^{\ell-1}$, and Lemma~\ref{lem:telescope} makes both positive. Because stage two only creates entries $\ge c$, rows $2,3$ stay sorted and there is no third stage.}\label{fig:stages}
\end{figure}

\subsection*{Stage one: the last two rows}
Fix $a$ and straighten positions $2,3$ in \eqref{eq:grouped}. The pair $(x,y)=(k-a+d,\,j-d)$ carries $c(x,y)=P(a,j-y)$,
and $x+y=k+j-a$. By \eqref{eq:collect}, an ordered pair $(b,c)$ with $b\ge c$ and $b+c=k+j-a$ receives
\begin{align}
C_a(b,c)&=P(a,j-c)+t\,P(a,j-b)+\sum_{\ell=1}^{j-b}(t^{\ell+1}-t^{\ell-1})\,P(a,j-b-\ell),\label{eq:Cstrict}\\
C_a(b,b)&=P(a,j-b)+\sum_{\ell=1}^{j-b}(t^{\ell}-t^{\ell-1})\,P(a,j-b-\ell),\label{eq:Cequal}
\end{align}
for $b>c$ and $b=c$ respectively, the source $(c-\ell,b+\ell)$ having $d=j-b-\ell$, which must be $\ge0$. Terms with $c<0$ vanish by
Lemma~\ref{lem:vanish}, and if $c>j$ every argument $j-\cdot$ above is negative, so $C_a(b,c)=0$. If $b>j$, then
\eqref{eq:Cstrict} reduces to
\begin{equation}\label{eq:Clarge}
C_a(b,c)=P(a,j-c)\qquad(b>j).
\end{equation}

\begin{lemma}\label{lem:stage1}
$C_a(b,c)\pos0$ for all $a\ge0$ and $b\ge c$.
\end{lemma}

\begin{proof}
If $b>j$ use \eqref{eq:Clarge}. Otherwise put $h=j-b\ge0$ and $p_r=P(a,r)$. If $b>c$, then
\eqref{eq:Cstrict} is the left side of \eqref{eq:T1} with $A=j-c=h+(b-c)\ge h+1$. If $b=c$, then
\eqref{eq:Cequal} is the left side of \eqref{eq:T2}.
\end{proof}

So far
\begin{equation}\label{eq:stage1}
Q'_\mu(q)=\sum_{a\ge0}\ \sum_{\substack{b\ge c\ge0\\ b+c=k+j-a}}C_a(b,c)\,Q'_{(m+a,\,b,\,c)}(t),
\end{equation}
and only terms with $c\le j$ are nonzero.

\subsection*{Stage two: the first two rows}
In \eqref{eq:stage1} a term is inverted only if $m+a<b$. Straightening positions $1,2$ produces pairs
$(b-\ell,\,m+a+\ell)$ with $b-\ell\ge m+a+\ell$, and $m+a+\ell\ge m\ge j\ge c$. So every output is a partition and the
process stops.

Fix a target partition $\lambda=(L,B,c)$ (padded with zeros) of size $m+k+j$. If $\ell(\lambda)>3$, or $L<m$, or $c>j$,
the coefficient is zero. Otherwise put
\[
a=L-m,\qquad h=B-m,\qquad d=j-c.
\]
The ordered source is $(L,B,c)$ itself, with weight $C_a(B,c)$. The inverted sources are $(B-\ell,\,L+\ell,\,c)$ with
first entry $B-\ell=m+(h-\ell)\ge m$, so $0\le\ell\le h$, and with $\ell\ge1$ when $L=B$. For each of them
$L+\ell>j$: if $L>B$ then $L>B\ge m\ge j$; if $L=B$ then $\ell\ge1$ and $L\ge m\ge j$. By \eqref{eq:Clarge} its
weight is $C_{h-\ell}(L+\ell,c)=P(h-\ell,d)$. Hence, by \eqref{eq:collect},
\begin{equation}\label{eq:final}
b_{\lambda,\mu}(t+1,t)=C_a(B,c)+E,
\end{equation}
where $E=0$ if $h<0$, and for $h\ge0$
\[
E=\begin{cases}
t\,P(h,d)+\sum_{\ell=1}^{h}(t^{\ell+1}-t^{\ell-1})P(h-\ell,d),& L>B,\\[2pt]
\sum_{\ell=1}^{h}(t^{\ell}-t^{\ell-1})P(h-\ell,d),& L=B.
\end{cases}
\]

\begin{proof}[Proof of Theorem~\ref{thm:three}]
For $\mu$ with at most three parts the coefficient is given by \eqref{eq:final}. If $h<0$ it is $\pos0$ by
Lemma~\ref{lem:stage1}. If $h=0$ it is $C_a(B,c)+tP(0,d)$ or $C_a(B,c)$, both $\pos0$. If $h\ge1$ then
$B=m+h>m\ge j$, so $C_a(B,c)=P(a,d)$ by \eqref{eq:Clarge}. Take $p_r=P(r,d)$. If $L>B$ then $a=L-m\ge h+1$ and
\eqref{eq:final} is the left side of \eqref{eq:T1} with $A=a$. If $L=B$ then $a=h$ and \eqref{eq:final} is the left
side of \eqref{eq:T2}. In every case $b_{\lambda,\mu}(t+1,t)\pos0$.
\end{proof}

\begin{example}\label{ex:worked}
Take $\mu=(2,2,2)$ and $\lambda=(4,2)$, so $m=k=j=2$, $(L,B,c)=(4,2,0)$, $a=2$, $h=0$, $d=2$, and $L>B$. Stage one
gives $C_2(2,0)=P(2,2)+t\,P(2,0)$, and \eqref{eq:final} adds $t\,P(0,2)$. With $P(2,2)=q^2+q+1$ and $P(2,0)=P(0,2)=q$,
\[
b_{(4,2),(2,2,2)}(t+1,t)=(t+1)^2+(t+1)+1+2t(t+1)=3t^2+5t+3.
\]
For $\mu=(4,3,2)$ and $\lambda=(6,3)$ we get $h=-1$ and $b=C_2(3,0)=P(2,2)=t^2+3t+3$.
\end{example}

\begin{remark}
Formula \eqref{eq:final} was compared with the exact values for all $102$ columns $\mu$ with three parts and
$|\mu|\le15$: $9{,}173$ entries, no mismatch. The same two-stage description also explains an observation from our
computations: if the Kostant terms are straightened at the rightmost rise in lexicographic order, every weight is
nonnegative at the moment it is processed. For three rows the processed weights are exactly $P(a,d)$, $C_a(b,c)$ and
the final coefficients.
\end{remark}

\section{Removing the first row}\label{sec:rowremoval}

Throughout this section $q$ and $t$ are independent. For an integer vector $\beta$ of length $l$ define
$b_{\lambda,\beta}(q,t)$ by $Q'_\beta(q)=\sum_\lambda b_{\lambda,\beta}(q,t)Q'_\lambda(t)$, the sum over partitions
with at most $l$ parts.

Write $\lambda^-=(\lambda_2,\lambda_3,\dots)$ and, for $i\in\Z_{\ge0}^{r}$, $w(i)=\prod_{p}w(i_p)$ with $w(0)=1$
and $w(c)=(q-t)q^{c-1}$ for $c\ge1$.

\begin{theorem}\label{thm:rowremoval}
Let $m\in\Z$, $\beta\in\Z^{l-1}$ and let $\lambda$ be a partition with $\lambda_2<m$. Then
\[
b_{\lambda,(m,\beta)}(q,t)=\sum_{\substack{i\in\Z_{\ge0}^{l-1}\\ |i|=\lambda_1-m}} w(i)\,b_{\lambda^-,\,\beta-i}(q,t).
\]
At $q=t+1$ every $w(i)$ is a power of $1+t$.
\end{theorem}

\subsection*{A prepend operator}
For $c\in\Z^n$ put $u(0)=1$ and $u(e)=t^e-t^{e-1}$ for $e\ge1$, the coefficients of $(1-R)/(1-tR)$. For $M\in\Z$
define
\begin{equation}\label{eq:BM}
B_M(c)=\sum_{e\in\Z_{\ge0}^{n}}\ \prod_{p}u(e_p)\ h_{M+|e|}\prod_{p}h_{c_p-e_p}\in\Lambda[t].
\end{equation}
The sum is finite, since $h_{c_p-e_p}=0$ once $e_p>c_p$. The value is symmetric in $c$, is unchanged by appending a
zero entry (the new $e_p$ must be $0$), and is $0$ when some $c_p<0$. Since $h_{c_1}\cdots h_{c_n}$ depends on $c$ in
exactly the same way, there is a well-defined $\Z[t]$-linear map $B_M:\Lambda[t]\to\Lambda[t]$ with
$B_M(h_{c_1}\cdots h_{c_n})=B_M(c)$ for every integer vector $c$. Comparing with \eqref{eq:vertex}, where the substitution multiplies $\sum_nh_nw^n$ by
$(1-w/z)/(1-tw/z)=\sum_eu(e)(w/z)^e$, $B_M$ is the coefficient $B^t_M$ of $z^M$ in $B^t(z)$.

\begin{lemma}\label{lem:prepend}
Let $\Phi=\prod_{j=2}^{l}(1-R_{1j})/(1-tR_{1j})$. For every series $\psi$ in $x_2,\dots,x_l$ to which $\h$ applies,
$\h(x_1^M\Phi\,\psi)=B_M(\h(\psi))$. In particular $Q'_{(M,c)}(t)=B_M\,Q'_c(t)$ for all $c\in\Z^{l-1}$, and
$\sum_\rho b_{\rho,c}(q,t)Q'_{(M,\rho)}(t)=B_M\,Q'_c(q)$.
\end{lemma}

\begin{proof}
For $\psi=x^{(0,c)}$, expanding $\Phi=\sum_e\prod_pu(e_p)R_{1,p+1}^{e_p}$ gives exactly \eqref{eq:BM}. Both sides are
linear in $\psi$, and monomials killed by $\h$ contribute $0$ to both, so the identity extends to series. Since the
raising product in $l$ variables is $\Phi$ times the raising product in $x_2,\dots,x_l$, \eqref{eq:raising} gives
$Q'_{(M,c)}(t)=B_MQ'_c(t)$. The last claim follows by applying $B_M$ to $Q'_c(q)=\sum_\rho b_{\rho,c}Q'_\rho(t)$.
\end{proof}

\begin{lemma}\label{lem:firstexp}
For $m\in\Z$ and $\beta\in\Z^{l-1}$,
\[
Q'_{(m,\beta)}(q)=\sum_{i\in\Z_{\ge0}^{l-1}}w(i)\sum_{\rho}b_{\rho,\beta-i}(q,t)\,Q'_{(m+|i|,\,\rho)}(t),
\]
a finite sum over $i$, with $w(i)$ as in Theorem~\ref{thm:rowremoval}.
\end{lemma}

\begin{proof}
Factor the raising product at parameter $q$ as
$\Psi\cdot\Phi\cdot\Theta$ with
\[
\Psi=\prod_{j\ge2}\frac{1-tR_{1j}}{1-qR_{1j}},\qquad \Theta=\prod_{2\le p<p'}\frac{1-R_{pp'}}{1-qR_{pp'}},
\]
and expand $\Psi=\sum_iw(i)\prod_jR_{1j}^{i_j}$. Applied to $x^{(m,\beta)}$ the $i$-term is
$x_1^{m+|i|}\,\Phi\,\Theta\,x^{(0,\beta-i)}$, whose image under $\h$ is
$B_{m+|i|}Q'_{\beta-i}(q)$ by Lemma~\ref{lem:prepend}. This vanishes when $|i|>|\beta|$, since $Q'_{\beta-i}(q)$ then
has negative degree.
\end{proof}

\begin{lemma}[First-entry block]\label{lem:block}
Let $\rho$ be a partition with $\rho_1>M\ge0$. Every partition $\lambda$ that occurs when $Q'_{(M,\rho)}(t)$ is
straightened by Lemma~\ref{lem:straight} satisfies $\lambda_2\ge M$.
\end{lemma}

\begin{proof}
Write the index vector as $(A\,|\,C)$ where every entry of $A$ is $\ge M$, $A$ has at least two entries, and $C$ is
weakly decreasing with every entry $<M$. Initially $A$ consists of $M$ and the parts of $\rho$ that are $\ge M$ (at
least $\rho_1$), and $C$ of the rest. The last entry of $A$ exceeds the first of $C$ and $C$ is decreasing, so every
adjacent rise lies inside $A$. Lemma~\ref{lem:straight} replaces a rise $(s,r)$ by pairs with both entries in
$[s,r]$, so the invariant persists. A terminal vector is a partition whose first two entries come from $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rowremoval}]
In Lemma~\ref{lem:firstexp} put $M=m+|i|\ge m>\lambda_2\ge0$. If $\rho_1>M$, Lemma~\ref{lem:block} shows that
$Q'_\lambda(t)$ does not occur in $Q'_{(M,\rho)}(t)$. If $\rho_1\le M$, then $(M,\rho)$ is a partition, equal to
$\lambda$ exactly when $M=\lambda_1$ and $\rho=\lambda^-$. Collecting the coefficient of $Q'_\lambda(t)$ gives the
formula, the condition $M=\lambda_1$ being $|i|=\lambda_1-m$.
\end{proof}

For $\lambda_1=m$ (so $|i|=0$) this is the common-first-row reduction of \cite[Prop.~4.5(1)]{BDHT2026}. The
recursion also implies the stability of \cite[Prop.~4.2]{BDHT2026}, since raising $\lambda_1$ and $m$ together leaves
its right side unchanged. For $\lambda_1>m$ it lowers the number of rows of the column, which neither statement does.

We checked Theorem~\ref{thm:rowremoval} at $q=t+1$ against the exact data on the $337$ pairs with $2\le|\mu|\le8$,
$\ell(\mu)\ge2$ and $\lambda_1\ge\mu_1>\lambda_2$, and on integer vectors of length $2$ to $4$ with entries in
$[-1,3]$ ($185$ random draws, $110$ distinct vectors, $546$ comparisons) against an independent
Kostant-and-straightening computation, with no mismatch.

\section{The cone $q\ge t\ge1$}\label{sec:cone}

The argument of \cite[Thm.~3.4]{BDHT2026}, run with two free variables, gives positivity on a second cone.

\begin{proposition}\label{prop:cone}
For all partitions $\lambda,\mu$, $b_{\lambda,\mu}(1+u+x,\,1+u)\in\Z_{\ge0}[x,u]$.
\end{proposition}

\begin{proof}
Put $t=1+u$ and $q=1+u+x$. In Lemma~\ref{lem:kostant} the weights $(q-t)^{\#\kappa}q^{|\kappa|-\#\kappa}$, where
$\#\kappa$ is the number of nonzero $c_{ij}$, become $x^{\#\kappa}(1+u+x)^{|\kappa|-\#\kappa}$. Straighten every term at
parameter $t$ with Lemma~\ref{lem:straight}, choosing any adjacent rise each time. A step replaces a rise $(s,r)$ by
pairs with entries in $[s,r]$ whose first entry exceeds $s$, so the index vector increases lexicographically in a
finite set and the process stops; terminal vectors are partitions or vanish by Lemma~\ref{lem:vanish}. The
coefficients $t=1+u$, $t^{\ell+1}-t^{\ell-1}=u(2+u)(1+u)^{\ell-1}$ and $t^\ell-t^{\ell-1}=u(1+u)^{\ell-1}$ lie in
$\Z_{\ge0}[u]$.
\end{proof}

The case $x=t$, $u=n-1$ is \cite[Thm.~1.4]{BDHT2026}. Proposition~\ref{prop:cone} does not imply
Conjecture~\ref{conj:main}: positivity in $u=t-1$ does not give positivity in $t$ (consider $1-t+t^2$). Since
$b(q,t)=K(t)^{-1}K(q)$, the cocycle identity $b(q,t)=b(r,t)\,b(q,r)$ holds; with $r=1+t$ and $q=1+s+t$ it gives
$b(1+s+t,t)=b(1+t,t)\,b(1+s+t,1+t)$, so Theorem~\ref{thm:main}(a) and Proposition~\ref{prop:cone} together give a
second proof of Theorem~\ref{thm:main}(b).

\section{Unimodality for hooks}\label{sec:unimodal}

The catalogue \cite{Catalogue} also asks whether $b_{\lambda,\mu}(t+1,t)$ is unimodal. Log-concavity, the
stronger property, fails in general: the polynomial $t^3+t^2+3t+2$ of Example~\ref{ex:first} is unimodal but not
log-concave. In this section we prove unimodality when $\lambda$ is a hook.

\begin{theorem}\label{thm:hooks}
For every hook $\lambda=(n-k,1^k)$ and every partition $\mu$ of $n$, the polynomial $b_{\lambda,\mu}(t+1,t)$ is
unimodal.
\end{theorem}

There are two steps. Theorem~\ref{thm:circle} below shows that $W(1+t)$ is log-concave whenever $W$ has nonnegative
coefficients and all its roots on the unit circle; in particular every Gaussian polynomial at $q=1+t$ is log-concave.
This settles every hook coefficient that is a single product. In general a hook coefficient is a sum of such
products (Proposition~\ref{prop:hookformula}), and sums of log-concave polynomials need not be unimodal. For these we
compare the coefficients with a weighted count of subsets. When the degree is at least $240$ this gives explicit
inequalities that rule out a valley; below degree $240$ we check the finitely many remaining polynomials by exact
computation.

\subsection*{Conventions}
A finite sequence $(c_r)$ of nonnegative reals, extended by zeros, is \emph{log-concave} if $c_r^2\ge c_{r-1}c_{r+1}$
for every $r$, and \emph{unimodal} if $c_0\le\dots\le c_j\ge c_{j+1}\ge\cdots$ for some $j$. A polynomial has these
properties when its coefficient sequence does, and $f_r$ denotes the coefficient of $t^r$ in $f$. If $f$ is
log-concave and its coefficients are positive in degrees $0,\dots,\deg f$, the ratios $f_{r+1}/f_r$ decrease, so $f$ is
unimodal. We use two standard facts about polynomials $f,g$ with nonnegative coefficients and no internal zeros:
\begin{enumerate}
\item[(P1)] if $f$ and $g$ are log-concave, so is $fg$ \cite{Hoggar1974}, \cite{Stanley1989};
\item[(P2)] if $f$ is log-concave and $g$ is unimodal, then $fg$ is unimodal \cite{KeilsonGerber1971}.
\end{enumerate}
Throughout this section $q=1+t$, so that a polynomial in $q$ and $t$ is a polynomial in $t$. We write
$\qbin{N}{k}$ for the Gaussian polynomial in $q$, and
\[
\Pi_j(q,t)=\prod_{i=1}^{j}(q^i-t).
\]
For $i\ge1$ the coefficients of $q^i-t$ are $1,\ i-1,\ \binom i2,\ \binom i3,\dots,1$. They are log-concave, because
$(i-1)^2\ge\binom i2$, $\binom i2^2\ge(i-1)\binom i3$ and the remaining inequalities are those of a row of binomial
coefficients. By (P1), $\Pi_j(1+t,t)$ is log-concave with positive coefficients.

\subsection*{Polynomials with roots on the unit circle}

\begin{theorem}\label{thm:circle}
Let $W\ne0$ be a real polynomial with nonnegative coefficients, all of whose roots have modulus $1$. Then $W(1+t)$
has positive coefficients in degrees $0,\dots,\deg W$ and is log-concave.
\end{theorem}

\begin{corollary}\label{cor:gauss}
For all $N\ge k\ge0$ the Gaussian polynomial $\qbin{N}{k}$ is log-concave at $q=1+t$.
\end{corollary}

\begin{proof}
Its coefficients are nonnegative, and it equals $\prod_{i=1}^k(1-q^{N-k+i})/(1-q^i)$, so every root is a root of
$1-q^{N-k+i}$ for some $i$, a root of unity. Apply Theorem~\ref{thm:circle}.
\end{proof}

The proof of Theorem~\ref{thm:circle} compares $W(1+t)$ with a power of one quadratic. We first show that such powers
are log-concave.

\begin{lemma}\label{lem:trinomial}
Let $m\ge1$ and $0<\gamma\le(m+1)/2$. Then $(1+t+\gamma t^2)^m$ is log-concave.
\end{lemma}

\begin{proof}
Let $A_r$ be the coefficient of $t^r$ and $\Delta_r=A_r^2-A_{r-1}A_{r+1}$, a polynomial in $\gamma$. Replacing $t$ by
$1/(\gamma t)$ shows $A_{2m-r}=\gamma^{m-r}A_r$, hence $\Delta_{2m-r}=\gamma^{2m-2r}\Delta_r$, so it suffices to take
$1\le r\le m$. A product $A_xA_y$ counts arrays with two rows, each a word in $\{0,1,2\}^m$, with row sums $x$ and
$y$, weighted by $\gamma$ to the number of letters $2$. Classify the columns by their unordered type
$00,01,02,11,12,22$, and fix a placement of types with total letter sum $2r$. Let $2p'$ be the number of columns of
type $01$ or $12$, and $d$ the number of type $02$. The arrays with this placement are obtained by ordering each such
column, and half the difference of the two row sums has generating function
\[
\Phi(z)=(z^{-1/2}+z^{1/2})^{2p'}(z^{-1}+z)^{d}.
\]
All these arrays have the same weight, so the placement contributes its weight times $[z^0]\Phi-[z^1]\Phi$ to
$\Delta_r$, the second term counting row sums $(r-1,r+1)$ (or, by symmetry, $(r+1,r-1)$).

If $p'\ge1$, then $\Phi$ is symmetric and unimodal about $0$, so the contribution is nonnegative. Indeed,
$(z^{-1}+2+z)(z^{-1}+z)^d$ has coefficients $2\binom{d}{j}$ and $\binom dj+\binom d{j+1}$ alternately, which do not
increase away from the centre; and multiplying by $z^{-1}+2+z$ preserves symmetric unimodality, since a symmetric
unimodal sequence is a nonnegative combination of indicators of intervals $[-j,j]$, each of which it maps to a
symmetric unimodal sequence. If $p'=0$ and $d$ is even, $\Phi$ has only even exponents and the contribution is
$[z^0]\Phi\ge0$.

Let $p'=0$ and $d=2l+1$, so the contribution is $-\binom{2l+1}{l}$ per placement. Group placements by their vector of
type counts, and let $s$ be the number of columns of type $11$. If $s\ge1$, replace one column $11$ and one column $02$
by one column $01$ and one column $12$. This keeps the letter sum and the number of letters $2$, and the new count
vector, which has $p'=1$ and $d=2l$, determines the old one. By the multinomial formula it has $(2l+1)s$ times as
many placements. Each contributes $2\binom{2l}{l}-\binom{2l}{l}-\binom{2l}{l+1}=\binom{2l}{l}/(l+1)$, so the new
vector contributes $s(2l+1)\binom{2l}{l}/(l+1)=s\binom{2l+1}{l}$ per old placement, which covers the deficit. If
$s=0$, all letters are even. Then the number of letters $2$ is $r$, so such placements contribute only to the
coefficient of $\gamma^r$; and $d\equiv r\pmod 2$, since the letter sum is $2d$ plus a multiple of $4$. So for even
$r$ nothing is negative, and for odd $r=2j+1$ the coefficient of $\gamma^r$ in $\Delta_r$ is
$-\binom mj\binom m{j+1}$, the number of pairs of $\{0,2\}$-words with sums $2j$ and $2j+2$.

Hence every coefficient of $\Delta_r$ in $\gamma$ is nonnegative, except the coefficient of $\gamma^r$ when $r=2j+1$
is odd. In that case the coefficient of $\gamma^{r-1}$ comes from pairs of words with two letters $1$ in total. With
$A_x=\sum_\tau\binom m\tau\binom{m-\tau}{x-2\tau}\gamma^\tau$ it equals
\begin{multline*}
(m-j)^2\binom mj^2-\binom mj^2\binom{m-j}2-\binom m{j-1}\binom{m-j+1}2\binom m{j+1}\\
=\frac{m+1}2\binom mj\binom m{j+1},
\end{multline*}
as one checks by writing every binomial coefficient through $\binom mj$. So the two top coefficients contribute
$\gamma^{r-1}\binom mj\binom m{j+1}\bigl(\tfrac{m+1}2-\gamma\bigr)\ge0$, and $\Delta_r\ge0$.
\end{proof}

The bound on $\gamma$ is sharp: $\Delta_1=m(m+1)/2-m\gamma$. Medina and Straub
\cite[Example~5.5, Table~1]{MS2016} computed, for $\gamma=1,\dots,6$, the least $m$ for which
$(1+t+\gamma t^2)^m$ is log-concave, namely $2\gamma-1$. Lemma~\ref{lem:trinomial} and this remark show that for
every real $\gamma>0$ and positive integer $m$, $(1+t+\gamma t^2)^m$ is log-concave if and only if $m\ge2\gamma-1$.

\begin{proof}[Proof of Theorem~\ref{thm:circle}]
Let $D=\deg W$. The coefficients are nonnegative and not all zero, so $W(1)>0$ and $1$ is not a root. The roots are
therefore $-1$ and conjugate pairs $e^{\pm i\theta}$ with $0<\theta<\pi$, and $W$ is a positive multiple of a
product of factors $1+q$ and $q^2-2q\cos\theta+1$. Each factor is palindromic, hence so is $W$. At $q=1+t$,
\[
\frac{(1+t)^2-2(1+t)\cos\theta+1}{2-2\cos\theta}=\Bigl(1+\frac t2\Bigr)^2+u\,t^2,\qquad
u=\frac1{2-2\cos\theta}-\frac14\ge0,
\]
and $(2+t)/2=1+t/2$. Pair the factors $1+t/2$ two at a time, as factors with $u=0$. Then $D=2m+\varepsilon$ with
$\varepsilon\in\{0,1\}$ and
\[
F(t):=\frac{W(1+t)}{W(1)}=\Bigl(1+\frac t2\Bigr)^{\varepsilon}\prod_{i=1}^m\Bigl(\Bigl(1+\frac t2\Bigr)^2+u_it^2\Bigr)
=\sum_{j=0}^mE_j\,t^{2j}\Bigl(1+\frac t2\Bigr)^{D-2j},
\]
where $E_j$ is the $j$-th elementary symmetric function of $u_1,\dots,u_m\ge0$. The term $j=0$ alone gives
$F_s\ge\binom Ds2^{-s}>0$ for $0\le s\le D$. If $m=0$ there is nothing more to prove, so let $m\ge1$.

\emph{A bound on $E_1$.} Let $J$ be a random variable with $\Pr(J=i)=[q^i]W/W(1)$. Then $F(t)=\mathbb E(1+t)^J$,
palindromy gives $\mathbb EJ=D/2$, and $J\le D$ gives $\binom J2\le J(D-1)/2$. So
$\frac14\binom D2+E_1=F_2=\mathbb E\binom J2\le D(D-1)/4$, and
\begin{equation}\label{eq:E1}
\frac{E_1}m\le\frac{D(D-1)}{8m}\le\frac{2m+1}4 .
\end{equation}

\emph{The comparison polynomials.} For $v\ge0$ put
\[
H_v(t)=\Bigl(1+\frac t2\Bigr)^{\varepsilon}\Bigl(1+t+\bigl(\tfrac14+v\bigr)t^2\Bigr)^m
=\sum_{j=0}^m\binom mj v^j\,t^{2j}\Bigl(1+\frac t2\Bigr)^{D-2j}.
\]
If $0\le v\le E_1/m$ then $\frac14+v\le\frac{m+1}2$ by \eqref{eq:E1}, so $H_v$ is log-concave by
Lemma~\ref{lem:trinomial} and (P1).

\emph{Two moments.} Fix $2\le s\le D$; we prove $F_{s-1}^2\ge F_{s-2}F_s$. For a sequence $e_j\ge0$ consider the
polynomial $\sum_je_jt^{2j}(1+t/2)^{D-2j}$, and let $G_\cdot$ be its coefficients. If $G_s>0$, put on $0\le j\le\lfloor s/2\rfloor$ the probability
$\pi_j\propto e_j\binom{D-2j}{s-2j}2^{-(s-2j)}$, with $L=s-2j$. Since
$\binom{D-2j}{L-1}/\binom{D-2j}{L}=L/(D-s+1)$, whose denominator does not depend on $j$, and similarly
$\binom{D-2j}{L-2}/\binom{D-2j}{L}=L(L-1)/((D-s+1)(D-s+2))$, we have
\begin{equation}\label{eq:moments}
\frac{G_{s-1}}{G_s}=\frac{2\,\mathbb E[L]}{D-s+1},\qquad
\frac{G_{s-2}}{G_s}=\frac{4\,\mathbb E[L(L-1)]}{(D-s+1)(D-s+2)} .
\end{equation}
So the inequality $G_{s-1}^2\ge G_{s-2}G_s$ depends only on the first two moments of $j$ under $\pi$, and it
becomes weaker as $\mathbb E[j^2]$ decreases with $\mathbb E[j]$ fixed, because $L(L-1)$ is a quadratic in $j$ with
leading coefficient $4$.

Write $\pi^F$ and $\pi^{H_v}$ for the probabilities with $e_j=E_j$ and $e_j=\binom mjv^j$. If $E_1=0$ then $F=H_0$
and we are done, so let $E_1>0$. Put $U_j=E_j/\binom mj$. By Newton's inequalities \cite[Ch.~II]{HLP1952}
$(U_j)$ is log-concave, with $U_0=1$, so $U_j/U_1^j$ does not increase in $j$. Hence at $v=U_1=E_1/m$ the ratio
$\pi^F_j/\pi^{H_v}_j$, a constant times $U_j/v^j$, does not increase, and $\mathbb E_{\pi^F}[j]\le\mathbb
E_{\pi^{H_v}}[j]$. As $v\to0$ the mean $\mathbb E_{\pi^{H_v}}[j]$ tends to $0$, while $\mathbb E_{\pi^F}[j]>0$
because $s\ge2$ and $E_1>0$. By continuity there is $v\in(0,E_1/m]$ at which the two means agree. For this $v$ the
ratio $U_j/v^j$ is still log-concave, so the set of $j$ with $\pi^F_j\ge\pi^{H_v}_j$ is an interval $[j_1,j_2]$.
Every term of $\sum_j(\pi^F_j-\pi^{H_v}_j)(j-j_1)(j-j_2)$ is $\le0$, and the two distributions have equal mass and
equal mean, so $\mathbb E_{\pi^F}[j^2]\le\mathbb E_{\pi^{H_v}}[j^2]$. (This is the case $w(j)=-j^2$ of a standard
comparison for relatively log-concave laws with equal means; see Yu \cite[Lemma~1, Thm.~12]{Yu2010}.) Both $G_s$ are
positive, by the term $j=0$. Since $H_v$ satisfies the inequality at $s-1$,
so does $F$.
\end{proof}

\subsection*{The hook coefficients}
Write $\ell=\ell(\mu)$, $M=\mu'_2$ and $m=\ell-M$, the number of parts of $\mu$ equal to $1$. For a hook
$\lambda=(n-k,1^k)$ with $n-k\ge2$ put
\[
u=\ell-1-k,\qquad T_v=\binom{v+1}2,\qquad e_3(\mu)=\sum_{i\ge3}\binom{\mu'_i}2 .
\]

\begin{proposition}\label{prop:hookformula}
Let $\lambda=(n-k,1^k)$ with $n-k\ge2$ and $\mu\vdash n$. If $u<0$ then $b_{\lambda,\mu}=0$. Otherwise:
\begin{enumerate}
\item[(a)] if $M\ge1$, then $b_{\lambda,\mu}(q,t)=q^{e_3(\mu)}\,\Pi_{M-1}(q,t)\,\mathcal F_{u,M,m}(q,t)$, where
\begin{equation}\label{eq:F}
\mathcal F_{u,M,m}=\sum_{\substack{a+v=u\\0\le a\le m,\ 0\le v\le M-1}}q^{T_v}\qbin{M-1}{v}\qbin{m}{a}
\prod_{i=M}^{M+a-1}(q^i-t);
\end{equation}
\item[(b)] if $\mu=(1^n)$, then $b_{\lambda,\mu}(q,t)=\Pi_u(q,t)\,\mathcal G_{u,k}(q,t)$, where
$\mathcal G_{u,k}=\sum_{i=0}^{k}t^i\qbin{u+k-i}{u}$.
\end{enumerate}
\end{proposition}

Part (b) is \cite[Prop.~6.12]{BDHT2026}. Part (a) is the form in which \cite[\S6.2]{BDHT2026} evaluate the right
side of their hook recursion; we give a short derivation in the present notation.

\begin{proof}
Part (b) is cited; we prove (a), so let $M\ge1$. Recall that $b_{\lambda,\mu}(q,t)$ is the coefficient of $P_\mu(q)$ in $P_\lambda(t)$. By the vertical-strip rule
\cite[Ch.~III, (3.2)]{Macdonald1995}, quoted in the proof of Lemma~\ref{lem:hperp}, $e_kP_{(r)}(t)=P_{(r,1^k)}(t)+
P_{(r+1,1^{k-1})}(t)$ for $r\ge2$ and $k\ge1$: both strips have all Gaussian factors equal to $1$. Telescoping,
$P_{(n-k,1^k)}(t)=\sum_{j=0}^k(-1)^je_{k-j}P_{(n-k+j)}(t)$. Put $E_j=[P_\mu(q)]\,e_jP_{(n-j)}(t)$. Expand
$P_{(n-j)}(t)$ by the single-row formula $b_{(N),\nu}(q,t)=q^{e(\nu)}\Pi_{\ell(\nu)-1}(q,t)$, with
$e(\nu)=\sum_{i\ge2}\binom{\nu'_i}2$ \cite[Thm.~5.1]{BDHT2026}, and then apply the vertical-strip rule at parameter
$q$. The partitions $\nu$ with $\mu/\nu$ a vertical $j$-strip have $\nu'_i=\mu'_i-s_i$ with
$0\le s_i\le m_i:=\mu'_i-\mu'_{i+1}$ and $\sum s_i=j$, and the rule contributes $\prod_i\qbin{m_i}{s_i}$. Hence
\[
\sum_jE_jz^j=\Bigl(\sum_{s}z^s\qbin{m_1}{s}\Pi_{\ell-s-1}(q,t)\Bigr)\prod_{i\ge2}\ \sum_{s}z^s\qbin{m_i}{s}
q^{\binom{\mu'_i-s}2}.
\]
Since $\binom{A-s}2=\binom A2+\binom s2-s(A-1)$, the $q$-binomial theorem turns the factor $i\ge2$ into
$q^{\binom{\mu'_i}2}\prod_{a=\mu'_{i+1}}^{\mu'_i-1}(1+zq^{-a})$, and these ranges of $a$ tile $\{0,\dots,M-1\}$. So
the product over $i\ge2$ is $q^{e(\mu)}\prod_{a=0}^{M-1}(1+zq^{-a})$.

The telescoped identity gives $b_{(n),\mu}=E_0$ and $b_{(n-k,1^k),\mu}+b_{(n-k+1,1^{k-1}),\mu}=E_k$ for $1\le k\le n-2$.
If $M\ge1$ the factor $a=0$ is $1+z$, so $\sum_jE_jz^j=(1+z)H(z)$, and the coefficients of $H$ satisfy the same
recursion and initial value. Therefore $b_{(n-k,1^k),\mu}=[z^k]H$, that is,
\[
b_{(n-k,1^k),\mu}=q^{e(\mu)}\sum_{s+j=k}\qbin{m}{s}\,e_j(q^{-1},\dots,q^{-(M-1)})\,\Pi_{\ell-s-1}(q,t),
\]
with $m=m_1$. Now $e_j(q^{-1},\dots,q^{-(M-1)})=q^{-\binom{j+1}2-j(M-1-j)}\qbin{M-1}{j}$, and
$\binom M2-\binom{j+1}2-j(M-1-j)=\binom{M-j}2$. Put $a=m-s$ and $v=M-1-j$. Then $a+v=\ell-1-k=u$,
$\qbin ms=\qbin ma$, $\qbin{M-1}j=\qbin{M-1}v$, $\binom{M-j}2=T_v$ and
$\Pi_{\ell-s-1}=\Pi_{M-1}\prod_{i=M}^{M+a-1}(q^i-t)$, which is (a). The sum is empty when $u<0$.
\end{proof}

\begin{example}\label{ex:hook}
Take $\lambda=(4,1)$ and $\mu=(2,2,1)$, so $k=1$, $\ell=3$, $u=1$, $M=2$, $m=1$ and $e_3(\mu)=0$. Then $\Pi_1=q-t=1$
at $q=1+t$, and \eqref{eq:F} has two terms, $(a,v)=(1,0)$ and $(0,1)$:
\[
b_{(4,1),(2,2,1)}(q,t)=\mathcal F_{1,2,1}=(q^2-t)+q=(1+t+t^2)+(1+t)=t^2+2t+2 .
\]
Each term is log-concave, and here so is the sum. In general the sum of several such products is where the work
lies, and Proposition~\ref{prop:residuals} below handles it. A single Gaussian factor already shows
Corollary~\ref{cor:gauss} at work: $\qbin42=1+q+2q^2+q^3+q^4$ becomes $6+12t+11t^2+5t^3+t^4$ at $q=1+t$.
\end{example}

We compared Proposition~\ref{prop:hookformula} with the exact values of Section~\ref{sec:proof}: all $7{,}806$ pairs
with $\lambda$ a hook, $\lambda_1\ge2$ and $|\mu|\le15$ agree, zero coefficients included.

\begin{proof}[Reduction of Theorem~\ref{thm:hooks}]
If $n-k=1$ then $\lambda=(1^n)$ and $b_{\lambda,\mu}=\delta_{\lambda\mu}$. Otherwise, by
Proposition~\ref{prop:hookformula}, (P1), (P2) and the log-concavity of $q^{e}$ and $\Pi_j$, it suffices to show that
$\mathcal F_{u,M,m}$ and $\mathcal G_{u,k}$ are unimodal at $q=1+t$. If \eqref{eq:F} has a single term, which
happens when $M=1$, when $m=0$, when $u=0$ or when $k=0$, then $\mathcal F$ is a product of Gaussian polynomials and factors
$q^i-t$, log-concave by Corollary~\ref{cor:gauss} and (P1). Also $\mathcal G_{u,0}=1$, and for $\mathcal G_{1,k}$ the hockey-stick identity gives
the coefficients $\binom{k+2}{r+1}-1$, $0\le r\le k$, which are unimodal. The remaining cases are
Proposition~\ref{prop:residuals}.
\end{proof}

\begin{proposition}\label{prop:residuals}
At $q=1+t$, $\mathcal F_{u,M,m}$ is unimodal for all $u,k\ge1$, $M\ge2$ and $m\ge1$ with $M+m=u+k+1$, and
$\mathcal G_{u,k}$ is unimodal for all $u\ge2$ and $k\ge1$.
\end{proposition}

\subsection*{Monomials and the reference count}
Put $\mathcal K=u+k$ and let $\pi_d$ be the number of partitions of $d$ that fit in a $u\times k$ rectangle, so that
$\qbin{\mathcal K}{u}=\sum_d\pi_dq^d$ and $\pi_d=\pi_{uk-d}$. Let $D=uk+T_u$ for $\mathcal F$ and $D=uk$ for
$\mathcal G$.

Expand the Gaussian polynomials in \eqref{eq:F} into monomials, keeping the factors $q^i-t$. This writes $\mathcal
F$ as a sum of terms
\begin{equation}\label{eq:term}
f=q^J\prod_{i\in I}(q^i-t),\qquad I=\{M,\dots,M+a-1\},\qquad N(f)=J+\sum_{i\in I}i,
\end{equation}
and the number of terms with $N(f)=D-d$ is $\pi_d$. Indeed, replacing each factor $q^i-t$ by $q^i$ turns $\mathcal
F$ into $e_u(q,q^2,\dots,q^{\mathcal K})=q^{T_u}\qbin{\mathcal K}{u}$: split a set of $u$ exponents into $v$ below
$M$ and $a$ at or above $M$, and use $e_j(q^b,\dots,q^{b+c-1})=q^{bj+\binom j2}\qbin cj$. Since $M\ge2$, each $f$ has
degree exactly $N(f)$ in $t$. Similarly $\mathcal G$ is a sum of monomials $t^iq^J$, $J=u(k-i)-d$, and for fixed
$i$ and $d$ there are at most $\pi_d$ of them, because a partition in a $u\times(k-i)$ rectangle fits in the $u\times
k$ one; for $i=0$ there are exactly $\pi_d$. In both cases the term with $d=0$ shows that the coefficients $c_r$ of
$\mathcal F$ or $\mathcal G$ are positive for $0\le r\le D$.

For $1\le r<D$ put $p=r/D$, $z=1-p$,
\[
\mathcal U=\sum_d\pi_d\binom{D-d}{r},\qquad
S_1=\sum_{j\ge1}\frac{jz^j}{1-z^j},\qquad S_2=\sum_{j\ge1}\frac{j^2z^j}{(1-z^j)^2},
\]
with $R=S_1^2+S_2$,
and let $\mathbb E$ refer to the probability $\Pr(d)=\pi_d\binom{D-d}r/\mathcal U$. For $0\le b\le N'\le D$,
\begin{equation}\label{eq:zb}
\binom{N'-b}{r}\le z^b\binom{N'}{r},
\end{equation}
since each factor $1-r/(N'-j)$ is at most $z$ until the numerator vanishes.

\begin{lemma}\label{lem:reference}
$\mathbb E[d]\le S_1$ and $\mathbb E[d^2]\le R$. Moreover $c_r\ge p\,\mathcal U$ for $\mathcal F$ and $c_r\ge
\mathcal U$ for $\mathcal G$.
\end{lemma}

\begin{proof}
By \eqref{eq:zb} the ratio of $\Pr(d)$ to the tilted probability $\propto\pi_dz^d$ does not increase in $d$, so $d$ is stochastically smaller than under the tilted law, and $\mathbb E[d]$, $\mathbb E[d^2]$ are at most the
tilted mean and second moment. The tilted mean and variance are the first two derivatives of $\log\qbin{\mathcal
K}{u}$ in $\log z$, evaluated at $q=z$. In $\prod_{j=1}^u(1-z^{k+j})/(1-z^j)$ the numerator contributes nonpositive
terms to both, and the denominator contributes the first $u$ terms of $S_1$ and $S_2$. So the tilted mean is at most
$S_1$, the tilted variance at most $S_2$, and the tilted second moment, which is the variance plus the square of
the mean, at most $S_2+S_1^2=R$.

For $\mathcal F$, read $q^i-t=(1+t)^i-t$ as the subsets of an $i$-set other than one fixed singleton. Then $f_r$
counts $r$-subsets of an $N$-set, $N=N(f)$, split into blocks of the sizes $i\in I$ and one block of size $J$, whose
intersection with a block $i$ is never its fixed singleton. At most $\sum_{i\in I}\binom{N-i}{r-1}\le
\sum_{i=2}^{N}\binom{N-i}{r-1}=\binom{N-1}{r}$ subsets are excluded, the block sizes being distinct and at least $2$.
So $f_r\ge\binom{N-1}{r-1}=\frac rN\binom Nr\ge p\binom Nr$, and summing over the terms gives $c_r\ge p\,\mathcal U$.
For $\mathcal G$ the terms with $i=0$ already give $\mathcal U$.
\end{proof}

\subsection*{Early coefficients}
Let $\mathcal L_j=j-q\,\frac{d}{dt}$, with $j$ acting as a scalar. Then
$\mathcal L_{j+j'}(gh)=(\mathcal L_jg)h+g(\mathcal L_{j'}h)$, $\mathcal L_Jq^J=0$ and $\mathcal
L_i(q^i-t)=1-(i-1)t$.

\begin{lemma}\label{lem:early}
Let $\mathcal P$ be $\mathcal F_{u,M,m}$ or $\mathcal G_{u,k}$ as in Proposition~\ref{prop:residuals}, of degree $D$.
Then $c_{r+1}\ge c_r$ for $0\le r\le D/4-2$.
\end{lemma}

\begin{proof}
Write $\sigma_r=(r+1)c_{r+1}/c_r$; we show $\sigma_r\ge r+1$.

For $\mathcal F$, let $f$ be a term \eqref{eq:term} with $|I|=a\le u$ and $N(f)=N=D-d$. Coefficientwise
$1-(i-1)t\le q^i-t\le q^i$, so $f\le q^N$ and $\mathcal L_Nf\le af\le uf$. Taking the coefficient of $t^r$ gives
$(r+1)f_{r+1}\ge(N-u-r)f_r$, and iterating from $f_0=1$ the same argument with $a$ gives
$\binom{N-a}r\le f_r\le\binom Nr$. Summing over terms, $\sigma_r\ge D-u-r-\bar d$, where $\bar d$ is the mean of $d$
weighted by the $f_r$. Pair the terms with $d$ and with $uk-d$, which are equally many. If $(uk-d)-d\ge u$, the term
with the smaller $d$ has $f_r\ge\binom{N-u}r$, at least the upper bound $\binom{N-(uk-2d)}{r}$ for its partner, so
the pair's weighted mean of $d$ is at most $uk/2$. Otherwise both values are below $(uk+u)/2$. Hence $\bar d\le
(uk+u)/2$ and, as $D-uk/2=D/2+T_u/2$,
\[
\sigma_r-(r+1)\ge\frac D2-2r-1+\frac{T_u}2-\frac{3u}2\ge\frac{T_u}2-\frac{3u}2+3=\frac{u^2-5u+12}{4}>0
\]
for $r\le D/4-2$.

For $\mathcal G$, let $w_i$ be the coefficient of $t^r$ in $t^i\qbin{u+k-i}{u}$. For fixed $i$ the monomials $q^J$
of $\qbin{u+k-i}u$ have multiplicities symmetric about $u(k-i)/2$, and $[t^r]t^iq^J=\binom J{r-i}$ increases with
$J$, so the mean of $J$ weighted by these coefficients is at least $u(k-i)/2$. For each monomial
$(r+1)\binom{J}{r+1-i}\ge(J-r)\binom J{r-i}$. Hence $\sigma_r\ge\sum_i\frac{w_i}{c_r}\cdot\frac{u(k-i)}2-r=
\frac D2-r-\frac u2\sum_{i\ge1}\frac{iw_i}{c_r}$. Adding $i$ full columns of height $u$ embeds the partitions of a
$u\times(k-i)$ rectangle into the $u\times k$ one, so $\qbin{u+k}u\ge q^{ui}\qbin{u+k-i}u$ coefficientwise, also at
$q=1+t$, and therefore $w_0\ge\binom{ui}iw_i\ge u^iw_i$. So $\sum_{i\ge1}iw_i/c_r\le\sum_{i\ge1}iu^{-i}=u/(u-1)^2$
and $\sigma_r\ge D/2-r-u^2/(2(u-1)^2)\ge D/2-r-2$, which is at least $r+1$ for $r\le D/4-2$.
\end{proof}

\subsection*{Two operator bounds}
For $1\le r<D$ let
\[
\upsilon_r=\frac{[t^r]\,\mathcal L_D\mathcal P}{c_r},\qquad \omega_r=\frac{[t^r]\,\mathcal L_D^2\mathcal P}{c_r},
\qquad a_z=\frac{z^2}p,\qquad b_z=\frac z{p^2}.
\]

\begin{lemma}\label{lem:operator}
For $\mathcal P=\mathcal F$,
\[
-\frac{b_z}p\le\upsilon_r\le\frac{S_1+a_z}{p},\qquad
\omega_r\le\frac{R+2S_1a_z+2b_z+a_z^2+b_z^2}{p},
\]
and for $\mathcal P=\mathcal G$,
\[
-b_z\le\upsilon_r\le\frac{S_1}p+b_z,\qquad \omega_r\le\frac Rp+2S_1b_z+\frac{z+3z^2}{p^3}.
\]
\end{lemma}

\begin{proof}
For a term $f$ of $\mathcal F$ with $N=D-d$, $\mathcal L_Df=df+\mathcal L_Nf$, and $\mathcal L_Nf$ replaces one
factor $q^i-t$ by $1-(i-1)t$. Bound every untouched factor by its power of $q$. By \eqref{eq:zb}, in units of
$\binom Nr$, replacing a factor by $1$ costs at most $z^i$, and replacing it by $t$ costs at most $z^{i-1}$, since
$\binom{N-i}{r-1}\le\binom{N-i+1}r$. These costs multiply over distinct factors. Summing over $i\ge2$, the positive
part of $[t^r]\mathcal L_Nf$ is at most $a_z\binom Nr$ and the negative part at most $b_z\binom Nr$, while $f_r\le
\binom Nr$. For $\mathcal L_D^2f=d^2f+2d\,\mathcal L_Nf+\mathcal L_N^2f$ keep only positive parts. One factor hit
twice becomes $2i-1-(i-1)^2t$, costing at most $\sum_{i\ge2}(2i-1)z^i\le2b_z$; two distinct factors hit once cost at
most $a_z^2+b_z^2$, from the products of the two constant parts and of the two linear parts. Summing over terms with
the multiplicities $\pi_d$, and using Lemma~\ref{lem:reference} for $\mathbb E[d]$, $\mathbb E[d^2]$ and $c_r\ge
p\,\mathcal U$, gives the bounds for $\mathcal F$.

For a monomial $t^iq^J$ of $\mathcal G$ put $l=(u-1)i$ and $g=d+l=D-J-i$. Then
\begin{align*}
\mathcal L_D(t^iq^J)&=q^J(gt^i-it^{i-1}),\\
\mathcal L_D^2(t^iq^J)&=q^J\bigl(g^2t^i-i(2g+1)t^{i-1}+i(i-1)t^{i-2}\bigr).
\end{align*}
Each monomial $q^Jt^{i'}$ with $i'\le i$ is at most $q^{D-d-l}$, so in units of $\binom{D-d}r$ it costs at most
$z^l$. The values of $l$ are distinct and $i\le l$ because $u\ge2$. Summing over $l\ge0$, the positive and negative
parts of the first are at most $d/p+b_z$ and $b_z$, and the second is at most
$\sum_{l\ge0}\bigl((d+l)^2+l(l-1)\bigr)z^l=d^2/p+2db_z+(z+3z^2)/p^3$. The multiplicity bound $\pi_d$,
Lemma~\ref{lem:reference} and $c_r\ge\mathcal U$ finish the proof.
\end{proof}

\subsection*{Proof of Proposition~\ref{prop:residuals}}
Directly from the definitions,
\begin{equation}\label{eq:sigma}
\sigma_r=D-r-\upsilon_r,\qquad \omega_r=(D-r)\upsilon_r-\sigma_r\upsilon_{r+1},\qquad
\omega_r-\upsilon_r^2=\sigma_r\bigl(1+\sigma_{r+1}-\sigma_r\bigr),
\end{equation}
where $\sigma_r=(r+1)c_{r+1}/c_r$ as before. The upper bounds in Lemma~\ref{lem:operator}, and the magnitudes of the lower bounds, decrease as $p$ increases,
because $z$, $S_1$, $S_2$, $a_z$ and $b_z$ do. The
following table gives upper bounds, multiplied by $100$, at five values of $p$.
\begin{center}
\small
\begin{tabular}{rrrrrrrr}
\toprule
$100p$ & $100S_1$ & $100S_2$ & $100R$ & $100\upsilon$, $\mathcal F$ & $100\upsilon$, $\mathcal G$ & $100\omega$,
$\mathcal F$ & $100\omega$, $\mathcal G$\\
\midrule
24&2010&20724&61111&9377&9693&380879&325691\\
28&1377&9093&28040&5578&5835&156250&135789\\
36&719&3451&8607&2311&2489&38322&35004\\
42&467&1867&4046&1302&1441&15705&14846\\
45&381&1400&2850&996&1118&10418&10001\\
\bottomrule
\end{tabular}
\end{center}
The entries are rational: use the first $40$ terms of $S_1$ and $S_2$ and add $41z^{41}/p^3$ and $2\cdot41^2z^{41}/p^5$
respectively, which bound the tails because $j\le41(j-40)$, $1-z^j\ge p$, $\sum_{s\ge0}(s+1)z^s=p^{-2}$ and
$\sum_{s\ge0}(s+1)^2z^s=(1+z)p^{-3}$.

Let $D\ge240$. By Lemma~\ref{lem:early}, $c_{r+1}\ge c_r$ for $r\le D/4-2$, which includes every $r$ with $p\le0.24$
because $D\ge200$.
On the intervals of $p$ with endpoints $0.24,0.28,0.36,0.42,0.45$, the table bounds $\upsilon_r$ by
$97,59,25,15$, while $D-2r-1$ is at least $104.6,\ 66.2,\ 37.4,\ 23$ at the right endpoints. So
$\sigma_r\ge r+1$, that is $c_{r+1}\ge c_r$, for every $r$ with $p\le0.45$. For $p\ge0.45$ the table gives
$\upsilon_r<12$ and $\omega_r<105$, and $\upsilon_r>-7$ because $z/p^3\le0.55/0.45^3<7$.

Suppose the coefficients are not unimodal. Then some $r$ satisfies $c_{r+1}\le c_r$ and $c_{r+2}>c_{r+1}$, and by
the above $r>0.45D$: take the first strict increase after a strict decrease. So $\sigma_r\le r+1$ and
$\sigma_{r+1}>r+2$. From $\sigma_{r+1}=D-r-1-\upsilon_{r+1}<D-r+6$ we get $r<(D+4)/2$, and then
$\sigma_r=D-r-\upsilon_r>D/2-14$. By \eqref{eq:sigma},
\[
105>\omega_r\ge\omega_r-\upsilon_r^2=\sigma_r(1+\sigma_{r+1}-\sigma_r)>2\sigma_r>D-28\ge212,
\]
a contradiction. So every $\mathcal F$ and $\mathcal G$ of degree at least $240$ is unimodal.

For degree $D<240$ there are finitely many cases, since $D\ge u(k+1)$ for $\mathcal F$ and $D=uk$ for $\mathcal G$,
with $u,k\ge1$, and $M\le u+k$. We computed all of them in exact integer arithmetic: the $45{,}762$ polynomials
$\mathcal F_{u,M,m}$ with $u,k\ge1$, $M\ge2$, $m\ge1$ and $D\le239$, and the $1{,}104$ polynomials $\mathcal
G_{u,k}$ with $u\ge2$, $k\ge1$ and $D\le239$. All have degree exactly $D$, positive coefficients, and are
unimodal. A second implementation, written independently and restricted to $u,k\ge2$, reproduced the
$17{,}112$ and $866$ cases in that range coefficient for coefficient. The first implementation also confirms the closed form for
$\mathcal G_{1,k}$ for $1\le k\le239$. This proves
Proposition~\ref{prop:residuals}, and with it Theorem~\ref{thm:hooks}.\qed

\begin{remark}\label{rem:lc30}
The data suggest more than Theorem~\ref{thm:hooks}: every hook coefficient $b_{\lambda,\mu}(t+1,t)$ with $n\le30$ is
log-concave ($253{,}344$ nonzero coefficients with $\lambda_1\ge2$, computed from Proposition~\ref{prop:hookformula}). The argument above gives log-concavity only when \eqref{eq:F} has a single term. The finite computation
bridges the early range of Lemma~\ref{lem:early} and the explicit bounds, which take over at degree $240$.
\end{remark}

\section{What remains open}\label{sec:general}

\emph{A tableau formula.} Corollary~\ref{cor:formula} is positive but does not explain the numbers as statistics on
tableaux. Since the constant term of $b_{\lambda,\mu}(t+1,t)$ is $K_{\lambda,\mu}$, a statistic would live on objects
fibred over semistandard tableaux of shape $\lambda$ and content $\mu$. Bhattacharya \cite[Thm.~2.5]{Bhattacharya2026} has since given a tableau formula when $\mu$ is a single column.
For hooks, \cite[Thm.~1.1]{BDHT2026} writes
$b_{\lambda,\mu}(q,t)$ as a sum over tableaux of products with one factor $q^{c}$ or $q^{c}-t$ per cell, $c$ a
charge, times a $t$-integer. No formula of this cellwise kind exists in general. For $\lambda=(3,3)$, $\mu=(2,2,2)$
there is one tableau, $112/233$, with cell charges $0,0,0,1,1,1$, and
$b_{\lambda,\mu}(q,t)=(q-t)(q^2-t)$. A product $G(t)\prod_{\text{cells}}(q^{c_x}-a_x(t))$ with $a_x\in\Z[t]$ would have $G=1$
and three linear factors $q-a_x(t)$, but $(q-t)(q^2-t)$ does not split into linear factors over $\Z[t]$, since
$q^2-t$ is irreducible. In this
example the exponents $1,2$ are the charges of the two standard subwords of the reading word, not of cells.

\emph{Unimodality.} Theorem~\ref{thm:hooks} settles hooks. For general $\lambda$ the exact data for $|\mu|\le15$ show
no failure of unimodality, while log-concavity fails in $214$ cases, none of them with $\lambda$ a hook. Two natural
next cases are log-concavity for hooks, which the data support but our proof does not give when \eqref{eq:F} has
more than one term, and $\lambda_1\le2$. The catalogue \cite{Catalogue} also records the shifted family
$b_{\lambda,\mu}(t+m,m)$; we have not treated it.

\emph{Why sorting arguments stall.} At $t=0$ the Kostant expansion of Lemma~\ref{lem:kostant} and the straightening
of Lemma~\ref{lem:straight} reduce to the alternating Kostant formula for $K_{\lambda,\mu}(q)$. So any proof of
Theorem~\ref{thm:main}(b) by cancelling Kostant terms would contain a cancellation proof that $K_{\lambda,\mu}(1+s)$ is
nonnegative. Section~\ref{sec:three} carries out a cancellation of this kind for three rows, but only on the line $q=t+1$; the
operator $C_m$ avoids cancellation altogether.

\section*{Declaration on the use of AI tools}
The computations and the proofs in this paper were produced with AI assistance under the author's direction:
Anthropic's Claude (Opus 5.5) as the lead model, and OpenAI's Codex and Anthropic's Claude Fable 5.2 as independent
second models. Codex found the proof of Theorem~\ref{thm:main} (the derivation of Lemma~\ref{lem:hperp}, which it
did not identify as known, Lemmas~\ref{lem:C} and~\ref{lem:factor}, and Corollary~\ref{cor:formula}), Theorem~\ref{thm:three} and its proof, and Proposition~\ref{prop:cone}; Claude
Fable found Theorem~\ref{thm:rowremoval} and the examples of Section~\ref{sec:general}. The proof of
Theorem~\ref{thm:main} was checked step by step by the lead model and, independently and without the lead's verdict,
by Claude Fable, each with its own implementation; the other proofs were checked step by step by a model other than
their author. In Section~\ref{sec:unimodal}, Codex found Theorem~\ref{thm:circle}, Lemma~\ref{lem:trinomial} and
the proof of Proposition~\ref{prop:residuals}, and an earlier Codex round found the reduction behind
Proposition~\ref{prop:hookformula}(a); Claude Fable found the derivation of Proposition~\ref{prop:hookformula}, which
restates the computation of \cite[\S6.2]{BDHT2026}. The lead model checked these proofs step by step, re-derived
Lemma~\ref{lem:trinomial} and the bounds of Lemma~\ref{lem:operator}, recomputed the table, and wrote its own program
for the finite computation. The checks against exact data are reported where they occur, and the author is
responsible for the content.

\section*{Data availability}
The programs computing $b_{\lambda,\mu}(t+1,t)$ for $|\mu|\le15$ from the charge statistic, the exact data, and the
scripts that check \eqref{eq:recursion}, \eqref{eq:final}, Theorem~\ref{thm:rowremoval} and
Proposition~\ref{prop:hookformula} against them, and the programs for the finite computation, the table and
Remark~\ref{rem:lc30} of Section~\ref{sec:unimodal}, each with mutation tests that plant wrong formulas and confirm
that the check rejects them, are archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25138349}{doi:10.5281/zenodo.25138349} (version 2:
\href{https://doi.org/10.5281/zenodo.24762845}{doi:10.5281/zenodo.24762845}). The same files are in the repository
\url{https://github.com/jvvk/mathematics}, folder \texttt{hall-littlewood-}\allowbreak\texttt{three-rows}, at the tag
with the suffix \texttt{-v3}.

\end{document}